\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Gluing orbits of a minimal AF relation in pairs along a sparse set removes exactly the free abelian groups of infinitesimals with torsion-free quotient},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}
\newcommand{\cY}{\mathcal Y}

\title{Gluing orbits of a minimal AF relation in pairs\\ along a sparse set removes exactly the free abelian groups\\ of infinitesimals with torsion-free quotient}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(\Gamma\) be a minimal ample group of homeomorphisms of a Cantor set; the orbit relations of these locally finite groups are the minimal AF relations. The invariant measures of \(\Gamma\) determine its dimension group up to the infinitesimals. We ask which groups \(F\) of infinitesimals disappear if orbits of \(\Gamma\) are glued together in pairs, along a closed set that meets every orbit in at most one point. The answer is: exactly the free abelian groups \(F\) for which the quotient of the dimension group by \(F\) is torsion-free. The closed set is the disjoint union of two copies of a space \(Y\), and one can prescribe \(Y\). If \(F\) has infinite rank, then every infinite compact metrizable totally disconnected space \(Y\) occurs. This is a counterpart, with elementary proofs, of theorems on minimal homeomorphisms: Putnam (1989) computed the group that disappears, and Giordano, Putnam and Skau (1995) start with an extension of dimension groups and construct a homeomorphism and a convergent sequence.

As an application we give a short proof of their theorem of 1995 that two minimal homeomorphisms of the Cantor set are orbit equivalent if and only if a homeomorphism carries the invariant probability measures of the first one onto those of the second one. One chooses a common extension of the two dimension groups that is free as an abelian group and removes two free abelian groups of infinitesimals. So neither homological algebra nor an absorption theorem is needed. The proof treats homeomorphisms and minimal AF relations at the same time, it contains the absorption theorem for the gluing of orbits in pairs along a closed set that meets every orbit in at most one point, and it gives the known fact that every homeomorphism that carries the invariant measures is a uniform limit of orbit equivalences.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The results}

A \emph{Cantor set} is a nonempty compact metrizable totally disconnected space without isolated points. An \emph{ample group} in the sense of Krieger \cite{Kri80} is a countable locally finite group \(\Gamma\) of homeomorphisms of a Cantor set \(X\) such that the set of the fixed points of every element is clopen and such that \(\Gamma\) contains every homeomorphism that coincides with elements of \(\Gamma\) on the sets of a finite clopen partition; an equivalent definition is recalled in Section~\ref{sec:ample}. We call \(\Gamma\) \emph{minimal} if all its orbits are dense. Let \(R_\Gamma\) be the relation of lying in the same orbit, and let \(M(\Gamma)\) be the set of the Borel probability measures on \(X\) that are invariant under \(\Gamma\). The orbit relations \(R_\Gamma\) of the minimal ample groups are the minimal AF relations of \cite{GPS04}.

The \emph{dimension group} \(D(\Gamma)\) is the quotient of the group \(C(X,\ZZ)\) of the continuous functions \(X\to\ZZ\) by the subgroup \(B(\Gamma)\) that is generated by the functions \(1_A-1_{\gamma A}\) with \(\gamma\in\Gamma\) and clopen \(A\). It is an ordered group, and by a theorem of Krieger this ordered group and the class of the constant function \(1\) together determine \(\Gamma\) up to conjugacy. The elements of \(D(\Gamma)\) whose integral is \(0\) for all measures in \(M(\Gamma)\) form the group \(\Inf D(\Gamma)\) of the \emph{infinitesimals}. The set \(M(\Gamma)\) does not see them: it determines \(D(\Gamma)/\Inf D(\Gamma)\) and nothing more.

Let \(\Lambda\) be an ample group that contains \(\Gamma\) and has the same invariant measures. Then \(D(\Lambda)\) is the quotient of \(D(\Gamma)\) by a group \(F=B(\Lambda)/B(\Gamma)\) of infinitesimals, and every orbit of \(\Lambda\) is a union of orbits of \(\Gamma\). The quotient \(D(\Gamma)/F\) is torsion-free, because dimension groups are (Lemma~\ref{l:basic} (a)). Conversely Putnam \cite[Theorem~3.1]{Put10} proved that every group \(F\) of infinitesimals with a torsion-free quotient \(D(\Gamma)/F\) arises in this way. The simplest way to enlarge the orbits is to glue them together in pairs. As in \cite{MR23}, we call a closed set \emph{sparse} for \(\Gamma\) if it meets every orbit of \(\Gamma\) in at most one point. We say that an ample group \(\Lambda\supseteq\Gamma\) \emph{arises from \(\Gamma\) by gluing orbits in pairs along} a sparse closed set \(S\) if there is a \(\pi\in\Lambda\) with \(\pi^2=\id\) and \(\pi(S)=S\), without fixed points in \(S\), such that \(\pi(x)\in\Gamma x\) for \(x\notin S\) and such that \(R_\Lambda\) is generated by \(R_\Gamma\) and the pairs \((x,\pi(x))\), \(x\in S\).

\begin{maintheorem}\label{thm:A}
Let \(\Gamma\) be a minimal ample group on \(X\), and let \(F\ne0\) be a subgroup of \(\Inf D(\Gamma)\) with a torsion-free quotient \(D(\Gamma)/F\). There is an ample group \(\Lambda\supseteq\Gamma\) with \(B(\Lambda)/B(\Gamma)=F\) that arises from \(\Gamma\) by gluing orbits in pairs along a sparse closed set \(S\) if and only if \(F\) is a free abelian group. In this case \(S\) is the disjoint union of a closed set \(S^+\) and its image \(\pi(S^+)\), and \(F\cong C(S^+,\ZZ)\). For every compact metrizable totally disconnected space \(Y\) with \(C(Y,\ZZ)\cong F\) one can choose \(\Lambda\) and \(S\) such that \(S^+\) is homeomorphic to \(Y\).
\end{maintheorem}

If \(F\) is free of finite rank \(r\), then \(C(Y,\ZZ)\cong F\) means that \(Y\) has \(r\) points. If \(F\) is free of infinite rank, then it means that \(Y\) is infinite; so \(S^+\) can be a convergent sequence with its limit, or a Cantor set.

Most of Theorem~\ref{thm:A} is known in other words. Let \(\varphi\) be a homeomorphism of \(X\) all of whose orbits are dense, let \(Y\ne\emptyset\) be a closed set that meets every orbit of \(\varphi\) in at most one point, and let \(\Gamma_Y\) be the ample group whose orbits one gets if one cuts the orbits of \(\varphi\) at the points of \(Y\). Putnam \cite[Theorem~4.1]{Put89} proved that the kernel of the homomorphism of \(D(\Gamma_Y)\) onto the dimension group of \(\varphi\) is isomorphic to \(C(Y,\ZZ)/\ZZ\), and this is a free abelian group. Giordano, Putnam and Skau \cite[Theorem~10.1 and p.~101]{GPS95} proved that every extension of simple dimension groups by a free abelian group of infinitesimals comes from such a pair of \(\varphi\) and \(Y\), where \(Y\) is a finite set or a convergent sequence with its limit. (If one glues the orbits of \(\Gamma_Y\) together again at all points of \(Y\) except one isolated point, then one gets an ample group with the same dimension group as \(\varphi\).) For ample groups the converse in Theorem~\ref{thm:A} can also be deduced from Putnam's theorems on the \(K\)-groups of groupoids \cite[Theorem~2.4]{Put98}, \cite[Section~6]{Put21}, because the \(C^*\)-algebra of an AF relation has the \(K_1\)-group \(0\); the gluing of two orbits is an example at the end of \cite[Section~3]{Put17}. Our proofs are elementary: the group \(\Gamma\) is given, and we glue. We have not found the statement on the shape in the literature.

If \(\Inf D(\Gamma)\cong\mathbb Q\), then no \(\Lambda\ne\Gamma\) arises from \(\Gamma\) by gluing orbits in pairs along a sparse set (Example~\ref{x:divisible}), and for the passage to \(D(\Gamma)/\Inf D(\Gamma)\) one needs more general closed sets, as in \cite{Put10,Mel26}.

Nevertheless Theorem~\ref{thm:A} is enough for the classification of minimal AF relations and of minimal homeomorphisms by their invariant measures, because one can first enlarge the dimension group. Two equivalence relations \(R\) on \(X\) and \(S\) on \(Y\) are called \emph{isomorphic}, \(R\cong S\), if there is a homeomorphism of \(X\) onto \(Y\) that carries the classes of \(R\) onto the classes of \(S\).

\begin{maintheorem}\label{thm:B}
For \(i=1,2\) let \(\Gamma_i\) be a minimal ample group on a Cantor set \(X_i\), let \(K_i\subseteq X_i\) be a closed set that is sparse for \(\Gamma_i\), possibly empty, and let \(\sigma_i\) be a homeomorphism of \(K_i\) with \(\sigma_i^2=\id\) and without fixed points. Let \(R_i\) be the equivalence relation that is generated by \(R_{\Gamma_i}\) and the pairs \((x,\sigma_i(x))\), \(x\in K_i\). If there is a homeomorphism of \(X_1\) onto \(X_2\) that carries \(M(\Gamma_1)\) onto \(M(\Gamma_2)\), then \(R_1\cong R_2\), and every such homeomorphism is a uniform limit of homeomorphisms that carry the classes of \(R_1\) onto the classes of \(R_2\).
\end{maintheorem}

For \(K_1=K_2=\emptyset\) this is the classification of the minimal AF relations \cite[Theorem~2.3]{GPS95}. For \(\Gamma_1=\Gamma_2\) and \(K_2=\emptyset\) it is an \emph{absorption theorem} \cite[Theorem~4.18]{GPS04}, \cite[Theorem~6.4]{MR23}: gluing the orbits of an ample group together in pairs along a sparse closed set does not change the relation, up to isomorphism.

Now let \(\varphi\) be a homeomorphism of \(X\) that is \emph{minimal}, that is, all its orbits are dense. Let \(R_\varphi\) be its orbit relation and \(M(\varphi)\) the set of its invariant Borel probability measures. Two homeomorphisms are \emph{orbit equivalent} if their orbit relations are isomorphic. If \(x\in X\), then \(R_\varphi\) is obtained from the relation of an ample group if one glues the two half-orbits \(\{\varphi^n(x):n\ge0\}\) and \(\{\varphi^n(x):n<0\}\) together. So the following theorem is the case of Theorem~\ref{thm:B} in which each \(K_i\) consists of two points.

\begin{maintheorem}[Giordano, Putnam, Skau]\label{thm:C}
Two minimal homeomorphisms \(\varphi\) of \(X\) and \(\psi\) of \(Y\), where \(X\) and \(Y\) are Cantor sets, are orbit equivalent if and only if there is a homeomorphism of \(X\) onto \(Y\) that carries \(M(\varphi)\) onto \(M(\psi)\). Every such homeomorphism is a uniform limit of homeomorphisms that carry the orbits of \(\varphi\) onto the orbits of \(\psi\).
\end{maintheorem}

One direction is easy: an orbit equivalence carries the invariant measures of \(\varphi\) onto those of \(\psi\), see Section~\ref{sec:homeo}. The other direction is surprising. A homeomorphism that carries \(M(\varphi)\) onto \(M(\psi)\) need not respect the orbits at all; by an example of M.~Boyle it can even map any two different points of an orbit into different orbits, see \cite[p.~53]{GPS95}. The statement on uniform limits is due to Giordano, Putnam and Skau, too: for \(\varphi=\psi\) it is \cite[Proposition~1.12]{GPS99}, and the general case follows from this case and the first statement. With \(K_1=\emptyset\) we also see that \(R_\varphi\) itself is isomorphic to a minimal AF relation \cite[Theorem~4.16]{GPS04}. Theorems~\ref{thm:B} and~\ref{thm:C} are known, or follow at once from known theorems; what we add to them is a short proof.

\subsection{Earlier proofs of Theorem~\ref{thm:C}}

In the original proof \cite{GPS95} a theorem of Cartan and Eilenberg on extensions of abelian groups gives a common extension of the dimension groups of two homeomorphisms by free abelian groups of infinite rank. The main step is the theorem that all such extensions come from homeomorphisms and closed sets along which one glues orbits \cite[Theorem~10.1]{GPS95}. Minimal AF relations are reduced to homeomorphisms \cite[Section~6]{GPS95}. Putnam \cite{Put10} gave a proof without homological algebra, first for AF relations and then for homeomorphisms; see also Chapters~12 to~14 of his book \cite{Put18}. He shows that the quotient of a dimension group by any group of infinitesimals is realized by a larger relation, if this quotient is torsion-free, and he uses the absorption theorem in the form of \cite{GMPS08}, which allows more general closed sets than sparse ones. Hamachi, Keane and Yuasa \cite{HKY11} gave a dynamical proof for homeomorphisms. Another one, by cutting and stacking in ample groups, is due to Melleray and Robert \cite{MR23}; Melleray \cite{Mel26} later found a gap in it and closed it by a proof of Matui's absorption theorem \cite{Mat08}. He writes that all known proofs are fairly technical. Giordano, Matui, Putnam and Skau \cite{GMPS10} extended the theorem to minimal actions of \(\ZZ^d\): the orbit relations of these actions are isomorphic to AF relations, too. Matui \cite{Mat02} extended the theorem to minimal homeomorphisms of locally compact Cantor sets. Recently Elliott, Li and Niu \cite{ELN26} extended it, together with the statement on uniform limits, to many homeomorphisms that are not minimal. Their proof finds isomorphic open subrelations of the two relations and uses an absorption theorem. In \cite[Section~8]{OE26} we gave another short proof of Theorem~\ref{thm:C}. It uses an absorption theorem for all closed sets of measure \(0\) and no dimension groups, and so it does not show what happens to the infinitesimals.

The proof given here combines ideas of the first two and of \cite{MR23}. It uses a common extension, as in \cite{GPS95}, and it divides by infinitesimals, as in \cite{Put10}. It works with ample groups and with cutting and stacking, as in \cite{MR23}. The last step is as there and as in \cite[Lemma~5.2]{GPS95}: two relations that arise from one ample group by gluing along homeomorphic sparse sets are isomorphic. What makes the proof short is Theorem~\ref{thm:A} and that the common extension can be chosen as a free abelian group, ordered by its image. One divides only by free abelian groups, as in \cite{GPS95}, and for these the closed sets meet every orbit in at most one point. We do not need an absorption theorem. The statement on uniform limits follows as in \cite{GPS99}, with a lemma that is due to Glasner and Weiss for homeomorphisms \cite[Proposition~2.6]{GW95}.

\subsection{The idea of the proofs}

If two orbits of \(\Gamma\) are glued together at the points \(x\) and \(x'\) by a homeomorphism \(\pi\) that maps small neighbourhoods \(A\) of \(x\) onto small neighbourhoods \(\pi(A)\) of \(x'\) and that belongs to \(\Gamma\) away from \(x\), then the class \([A]-[\pi(A)]\) does not depend on \(A\). It is infinitesimal and becomes \(0\) in the new dimension group. If one glues along a sparse closed set homeomorphic to \(Y\sqcup Y\), then the dimension group is divided by a group isomorphic to \(C(Y,\ZZ)\), and this is a free abelian group (Proposition~\ref{p:free}). For the other direction we construct the sets \(A\) and \(\pi(A)\) for smaller and smaller parts of \(Y\) at the same time (Proposition~\ref{p:gluing}).

For Theorem~\ref{thm:B} let \(\Gamma_1\) and \(\Gamma_2\) have the same invariant measures. The groups of infinitesimals are not free in general, and therefore we use a common extension. The groups \(D(\Gamma_1)\) and \(D(\Gamma_2)\) have the same quotient \(G\) by the infinitesimals. We take a free abelian group \(E\) with surjective homomorphisms onto \(D(\Gamma_1)\) and \(D(\Gamma_2)\) that agree after the passage to \(G\), and we order \(E\) by its image in \(G\). Then \(E\) is the dimension group of an ample group \(\Gamma\), and the kernels of the two homomorphisms are free abelian groups of infinitesimals. So both \(R_{\Gamma_1}\) and \(R_{\Gamma_2}\) arise from \(R_\Gamma\) by gluing along sparse sets, and we can choose these sets homeomorphic to each other. By a version of Krieger's theorem that is due to Melleray and Robert in this form (Theorem~\ref{t:krieger}), a homeomorphism between two sparse sets extends to a homeomorphism of the whole space that normalizes \(\Gamma\). It carries one of the glued relations onto the other.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its new results have not yet been reviewed and understood in full by a human reader.

\section{Ample groups}\label{sec:ample}

\subsection{Towers}

Let \(X\) be a Cantor set. The clopen subsets of \(X\) form a countable Boolean algebra and generate the topology. Homeomorphisms of \(X\) onto \(Y\) correspond to isomorphisms of the Boolean algebras of the clopen sets. We write \(C(X,\ZZ)\) for the group of the continuous functions \(X\to\ZZ\) and \(1_A\) for characteristic functions.

A \emph{tower} on \(X\) is a finite family of disjoint nonempty clopen sets \(A_1,\dots,A_n\), its \emph{floors}, together with homeomorphisms \(\tau_{ij}\) of \(A_j\) onto \(A_i\) such that \(\tau_{ij}\tau_{jk}=\tau_{ik}\) for all \(i,j,k\); so \(\tau_{ii}=\id\). We call the \(\tau_{ij}\) the \emph{tower maps}, \(n\) the \emph{height} of the tower, and the sets \(\{\tau_{ij}(x):1\le i\le n\}\), \(x\in A_j\), its \emph{fibres}. A \emph{tower partition} is a finite set \(\cT\) of towers whose floors form a partition of \(X\). Let \(G(\cT)\) be the group of all homeomorphisms of \(X\) that permute the floors of each tower and coincide with a tower map on every floor. It is finite, and its orbits are the fibres. A tower partition \(\cT'\) \emph{refines} \(\cT\) if every floor of \(\cT'\) is contained in a floor of \(\cT\) and \(G(\cT)\subseteq G(\cT')\). This means that the towers of \(\cT'\) are composed of copies of towers of \(\cT\): if a floor \(A\) of \(\cT'\) is contained in the floor \(A_j\) of a tower of \(\cT\) as above, then all \(\tau_{ij}(A)\) are floors of the tower that contains \(A\), and the restrictions of the \(\tau_{ij}\) are tower maps.

If a tower with the floors \(A_i\) is given and \(A_1\) is divided into nonempty clopen sets, then the images of these sets under the \(\tau_{i1}\) form several towers with the same fibres. We say that the tower has been \emph{cut}.

An \emph{ample group} on \(X\) is a group \(\Gamma=\bigcup_nG(\cT_n)\), where \(\cT_0,\cT_1,\dots\) are tower partitions, each of which refines the one before, such that every clopen set is a union of floors of \(\cT_n\) for all large \(n\). By \cite[Lemma~2.1]{Kri80} this is equivalent to the definition in the introduction. It is clear from this definition that \(\Gamma\) is \emph{full}: a homeomorphism that coincides with elements of \(\Gamma\) on the sets of a finite clopen partition belongs to \(\Gamma\). If \(\cT\) is any tower partition with \(G(\cT)\subseteq\Gamma\), then \(\cT_n\) refines \(\cT\) for all large \(n\). The classes of the orbit relation \(R_\Gamma\) are the increasing unions of the fibres. Let \(M(\Gamma)\) be the set of the Borel probability measures on \(X\) that are invariant under \(\Gamma\). It is compact in the weak\(^*\) topology.

\subsection{The dimension group}

Let \(\Gamma=\bigcup_nG(\cT_n)\) be an ample group on \(X\), and let \(B(\Gamma)\subseteq C(X,\ZZ)\) be the subgroup that is generated by the functions \(1_A-1_{\gamma A}\) with clopen \(A\) and \(\gamma\in\Gamma\). If \(f\in C(X,\ZZ)\) is constant on the floors of a tower \(T\), let \(f(T)\) be the sum of the values of \(f\) on the floors of \(T\). So \(1_U(T)\) is the number of the floors of \(T\) in \(U\).

\begin{lemma}\label{l:basic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A function \(f\in C(X,\ZZ)\) belongs to \(B(\Gamma)\) if and only if \(f(T)=0\) for all \(T\in\cT_n\) and all large \(n\).
\item For clopen sets \(U\) and \(V\) we have \(1_U-1_V\in B(\Gamma)\) if and only if \(V=\gamma U\) for some \(\gamma\in\Gamma\).
\item Let \(\Gamma\) be minimal and \(U\ne\emptyset\) clopen. For every \(N\) we have \(1_U(T)\ge N\) for all \(T\in\cT_n\) and all large \(n\). There is a \(c>0\) with \(\mu(U)\ge c\) for all \(\mu\in M(\Gamma)\), and for every \(\eps>0\) every point of \(X\) has a clopen neighbourhood \(W\) with \(\mu(W)\le\eps\) for all \(\mu\in M(\Gamma)\).
\item Let \(\Gamma\) be minimal, and let \(f\in C(X,\ZZ)\) satisfy \(\int f\,d\mu>0\) for all \(\mu\in M(\Gamma)\). Then \(f(T)>0\) for all \(T\in\cT_n\) and all large \(n\). If \(V\) is clopen and \(\int f\,d\mu<\mu(V)\) for all \(\mu\in M(\Gamma)\), then there is a clopen set \(W\subseteq V\) with \(1_W-f\in B(\Gamma)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(\gamma\in G(\cT_n)\), and let \(A\) be a union of floors of \(\cT_n\). Then \((1_A-1_{\gamma A})(T)=0\) for all \(T\in\cT_m\) with \(m\ge n\). Conversely, let \(f\) be constant on the floors of \(\cT_n\) and \(f(T)=0\) for all \(T\in\cT_n\). If we choose a floor \(A_T\) in every \(T\), then \(f\) is the sum of the functions \(f(A)(1_A-1_{A_T})\) over all \(T\) and all floors \(A\) of \(T\).

(b) If \(1_U-1_V\in B(\Gamma)\), then for large \(n\) every tower of \(\cT_n\) has as many floors in \(U\) as in \(V\). So some element of \(G(\cT_n)\) carries \(U\) onto \(V\).

(c) By minimality and compactness \(X\) is the union of finitely many sets \(\gamma U\), \(\gamma\in I\). Let \(n\) be so large that \(I\subseteq G(\cT_n)\) and that \(U\) is a union of floors of \(\cT_n\). A floor \(A\) of \(\cT_n\) is contained in some \(\gamma U\), and then the floor \(\gamma^{-1}A\) of the same tower lies in \(U\). So every tower has a floor in \(U\). Since \(U\) contains \(N\) disjoint nonempty clopen sets, there are at least \(N\) of them if \(n\) is large. For \(\mu\in M(\Gamma)\) we have \(\mu(U)\ge1/|I|\). For \(U=X\) we see that the heights of the towers of \(\cT_n\) are at least \(N\) for large \(n\). So a floor of \(\cT_n\) has at most the measure \(1/N\).

(d) Suppose that there are infinitely many \(n\) and \(T_n\in\cT_n\) with \(f(T_n)\le0\). Let \(\mu_n\) be the uniform distribution on a fibre of \(T_n\). It is invariant under \(G(\cT_n)\), and \(\int f\,d\mu_n\le0\). A weak\(^*\) limit point of these measures belongs to \(M(\Gamma)\) and contradicts the hypothesis. In the second statement we also have \((1_V-f)(T)>0\) for all \(T\in\cT_n\) and large \(n\). So we can choose \(f(T)\) of the floors of \(T\) in \(V\), for every \(T\). Let \(W\) be the union of the chosen floors. Then \((1_W-f)(T)=0\) for all \(T\in\cT_n\), and (a) applies.
\end{proof}

Let \(D(\Gamma)=C(X,\ZZ)/B(\Gamma)\). We write \([f]\) for the class of \(f\) and \([U]\) for \([1_U]\). By (a) the group \(D(\Gamma)\) is torsion-free. Let \(\Gamma\) be minimal. We call \([f]\) \emph{positive} and write \([f]>0\) if \(\int f\,d\mu>0\) for all \(\mu\in M(\Gamma)\). Let \(D(\Gamma)^+\) be the set of the positive classes together with \(0\). By (c) and (d) it is the set of the classes of the functions \(f\ge0\): if \([f]>0\), then \([f]=\sum_Tf(T)[A_T]\) with floors \(A_T\) of the towers \(T\in\cT_n\) for a large \(n\), and \(f(T)>0\). So \(D(\Gamma)\) is an ordered group, and we call \([X]\) its \emph{unit}. The class of \(f\) is called \emph{infinitesimal} if \(\int f\,d\mu=0\) for all \(\mu\in M(\Gamma)\). The group \(\Inf D(\Gamma)\) of the infinitesimal classes has a torsion-free quotient.

Part (d) of Lemma~\ref{l:basic} and the following lemma are due to Glasner and Weiss \cite[Lemma~2.5, Proposition~2.6]{GW95} for homeomorphisms and to Melleray and Robert \cite[Lemma~3.4]{MR23} for ample groups.

\begin{lemma}\label{l:equal}
Let \(\Gamma\) be a minimal ample group on \(X\), and let \(U\) and \(V\) be nonempty clopen sets with \(\mu(U)=\mu(V)\) for all \(\mu\in M(\Gamma)\). There is a homeomorphism \(\gamma\) of \(U\) onto \(V\) with \(\gamma(x)\in\Gamma x\) for all \(x\in U\).
\end{lemma}

\begin{proof}
Let \(a\in U\). Since the orbit of \(a\) is dense, there is a \(b\in V\cap\Gamma a\). We construct decreasing sequences of clopen neighbourhoods \(U_0=U,U_1,\dots\) of \(a\) and \(V_0=V,V_1,\dots\) of \(b\), whose intersections are \(\{a\}\) and \(\{b\}\), such that \(\mu(U_n)=\mu(V_n)\) for all \(\mu\in M(\Gamma)\) and \([U_n\setminus U_{n+1}]=[V_n\setminus V_{n+1}]\). Let \(U_n\) and \(V_n\) be given, and let \(n\) be even. We choose any clopen neighbourhood \(U_{n+1}\subsetneq U_n\) of \(a\). By Lemma~\ref{l:basic} (c) there is a clopen neighbourhood \(V'\subseteq V_n\) of \(b\) with \(\mu(V')<\mu(U_{n+1})\) for all \(\mu\in M(\Gamma)\). Then \(0<\mu(U_n\setminus U_{n+1})<\mu(V_n\setminus V')\), and by Lemma~\ref{l:basic} (d) there is a clopen set \(W\subseteq V_n\setminus V'\) with \([W]=[U_n\setminus U_{n+1}]\). We put \(V_{n+1}=V_n\setminus W\). For odd \(n\) we choose \(V_{n+1}\) and find \(U_{n+1}\) in the same way. So the intersections can be made as small as required. By Lemma~\ref{l:basic} (b) there are \(\gamma_n\in\Gamma\) with \(\gamma_n(U_n\setminus U_{n+1})=V_n\setminus V_{n+1}\). Let \(\gamma=\gamma_n\) on \(U_n\setminus U_{n+1}\) and \(\gamma(a)=b\). This is a bijection that maps \(U_n\) onto \(V_n\) for all \(n\), and so it is a homeomorphism.
\end{proof}

\subsection{Krieger's theorem}

Krieger \cite[Theorem~3.5]{Kri80} proved that an ample group is determined up to conjugacy by its ordered dimension group with the unit. We need the following stronger form. Except for the statement on the classes \([g(A)]\) it is \cite[Theorem~3.11]{MR23}. An extension theorem for more general closed sets was proved before in \cite[Lemma~4.15]{GPS04}. We follow the proof in \cite[Section~3]{MR23} and keep track of the classes in the dimension groups.

\begin{theorem}[Krieger; Giordano, Putnam, Skau; Melleray, Robert]\label{t:krieger}
Let \(\Gamma\) and \(\Lambda\) be minimal ample groups on \(X\) and \(Y\), and let \(\theta\) be an isomorphism of \(D(\Gamma)\) onto \(D(\Lambda)\) with \(\theta(D(\Gamma)^+)=D(\Lambda)^+\) and \(\theta[X]=[Y]\). Let \(K\subseteq X\) and \(L\subseteq Y\) be closed sets that are sparse for \(\Gamma\) and \(\Lambda\), and let \(h\) be a homeomorphism of \(K\) onto \(L\). There is a homeomorphism \(g\) of \(X\) onto \(Y\) with \(g\Gamma g^{-1}=\Lambda\) and \(g|_K=h\) such that \([g(A)]=\theta[A]\) for all clopen sets \(A\subseteq X\).
\end{theorem}

\begin{lemma}\label{l:sparse}
Let \(\Lambda\) be a minimal ample group on \(Y\) and \(L\subseteq Y\) a closed set that is sparse for \(\Lambda\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\cS\) be a tower partition of \(Y\) with \(G(\cS)\subseteq\Lambda\). One can cut the towers of \(\cS\) in such a way that every new tower has at most one floor that meets \(L\). We say that such a tower partition is \emph{adapted} to \(L\).
\item For every \(\eps>0\) there is a clopen set \(C\supseteq L\) with \(\mu(C)\le\eps\) for all \(\mu\in M(\Lambda)\).
\item Let \(V\subseteq Y\) be clopen, let \(P\subseteq L\cap V\) be clopen in \(L\), and let \(d\in D(\Lambda)\) with \(d>0\) and \([V]-d>0\). There is a clopen set \(W\subseteq V\) with \([W]=d\) and \(W\cap L=P\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(A_1,\dots,A_n\) be the floors of a tower \(S\) of \(\cS\) and \(\tau_{ij}\) its tower maps. Since \(L\) is sparse, the closed subsets \(\tau_{1j}(L\cap A_j)\), \(1\le j\le n\), of \(A_1\) are disjoint. So there is a partition of \(A_1\) into clopen sets \(D_1,\dots,D_n\), some of which may be empty, with \(\tau_{1j}(L\cap A_j)\subseteq D_j\). If we cut \(S\) according to this partition, then in the tower that contains \(D_j\) only the floor \(\tau_{j1}(D_j)\) can meet \(L\). This is (a). The set \(C_S=\bigcup_j\tau_{j1}(D_j)\) contains the part of \(L\) in \(S\), and \(\mu(C_S)=\sum_j\mu(D_j)=\mu(A_1)=\frac1n\mu(A_1\cup\dots\cup A_n)\) for \(\mu\in M(\Lambda)\). By Lemma~\ref{l:basic} (c) we can choose \(\cS\) such that all towers have at least the height \(1/\eps\), and then the union \(C\) of the sets \(C_S\) has the property (b).

(c) By (b) there are disjoint clopen sets \(C_1\supseteq P\) and \(C_2\supseteq L\setminus P\) with \(C_1\subseteq V\) and \(d-[C_1]>0\) and \([V]-d-[C_2]>0\), because the integrals of \(d\) and of \([V]-d\) have a positive lower bound on the compact set \(M(\Lambda)\). By Lemma~\ref{l:basic} (d) there is a clopen set \(W'\subseteq V\setminus(C_1\cup C_2)\) with \([W']=d-[C_1]\). Let \(W=C_1\cup W'\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:krieger}}]
We consider triples \((\cT,\cS,\Phi)\) of a tower partition \(\cT\) of \(X\) with \(G(\cT)\subseteq\Gamma\) that is adapted to \(K\), a tower partition \(\cS\) of \(Y\) with \(G(\cS)\subseteq\Lambda\) that is adapted to \(L\), and a bijection \(\Phi\) of the set of the floors of \(\cT\) onto the set of the floors of \(\cS\) that maps towers onto towers and satisfies
\begin{equation}\label{e:triple}
[\Phi(A)]=\theta[A],\qquad\Phi(A)\cap L=h(A\cap K)
\end{equation}
for all floors \(A\). An example is \(\Phi(X)=Y\) for the towers \(X\) and \(Y\) of height \(1\).

\emph{One step.} Let \((\cT,\cS,\Phi)\) be such a triple, and let \(\cT'\) be a tower partition that refines \(\cT\), is adapted to \(K\) and satisfies \(G(\cT')\subseteq\Gamma\). We construct a triple \((\cT',\cS',\Phi')\) such that \(\cS'\) refines \(\cS\) and
\begin{equation}\label{e:compatible}
\Phi'(\tau(A'))=\tau^\Phi(\Phi'(A'))\subseteq\Phi(\tau(A))
\end{equation}
for all tower maps \(\tau\) of \(\cT\), defined on a floor \(A\), and all floors \(A'\subseteq A\) of \(\cT'\); here \(\tau^\Phi\) is the tower map of \(\cS\) from \(\Phi(A)\) to \(\Phi(\tau(A))\).

In every tower \(T\) of \(\cT\) we choose a floor \(A_T\). If one of the floors meets \(K\), then we take this one. So the other floors of \(T\) do not meet \(K\), and the floors of \(\Phi(T)\) different from \(\Phi(A_T)\) do not meet \(L\). Let \(A_T\) be the union of the floors \(C_1,\dots,C_p\) of \(\cT'\). By Lemma~\ref{l:sparse} (c) we find one after the other disjoint clopen subsets \(W_1,\dots,W_{p-1}\) of \(\Phi(A_T)\) with \([W_i]=\theta[C_i]\) and \(W_i\cap L=h(C_i\cap K)\). The rest \(W_p\) of \(\Phi(A_T)\) has the same properties. We put \(\Phi'(C_i)=W_i\) and \(\Phi'(\tau(C_i))=\tau^\Phi(W_i)\) for the tower maps \(\tau\) of \(T\) that are defined on \(A_T\). Then \eqref{e:compatible} is satisfied, and \eqref{e:triple} is satisfied for the floors of \(\cT'\).

It remains to define the towers of \(\cS'\). A tower \(T'\) of \(\cT'\) is composed of copies of towers of \(\cT\). Let \(C_0,\dots,C_q\) be the floors of \(T'\) that are contained in the sets \(A_T\), \(T\in\cT\). They have the same class in \(D(\Gamma)\), and so the sets \(\Phi'(C_i)\) have the same class in \(D(\Lambda)\). By Lemma~\ref{l:basic} (b) there are elements \(\lambda_i\) of \(\Lambda\) that map \(\Phi'(C_0)\) onto \(\Phi'(C_i)\). Together with the tower maps of \(\cS\) they define a tower whose floors are the sets \(\Phi'(A')\) for the floors \(A'\) of \(T'\). In this way we get a tower partition \(\cS'\) that refines \(\cS\). We have \(G(\cS')\subseteq\Lambda\), because \(\Lambda\) is full, and \(\cS'\) is adapted to \(L\) by \eqref{e:triple}.

\emph{The homeomorphism.} We can exchange the roles of \(\Gamma\) and \(\Lambda\). Let \(\Gamma=\bigcup_nG(\cT_n)\) and \(\Lambda=\bigcup_nG(\cS_n)\) as in the definition of ample groups. For every tower partition \(\cT\) with \(G(\cT)\subseteq\Gamma\) and every \(n\) there is by Lemma~\ref{l:sparse} (a) one that refines \(\cT\) and \(\cT_n\) and is adapted to \(K\). So we get a sequence of triples \((\cT_n',\cS_n',\Phi_n)\), each obtained from the one before by a step, such that \(\cT'_n\) refines \(\cT_n\) for odd \(n\) and \(\cS'_n\) refines \(\cS_n\) for even \(n\). By \eqref{e:compatible} the maps \(\Phi_n\) define an isomorphism of the Boolean algebras of the clopen sets. It comes from a homeomorphism \(g\) of \(X\) onto \(Y\) with \(g(A)=\Phi_n(A)\) for the floors \(A\) of \(\cT_n'\). So \([g(A)]=\theta[A]\) for all clopen \(A\) by \eqref{e:triple}, and by \eqref{e:compatible} \(g\) carries the tower maps of \(\cT_n'\) into those of \(\cS_n'\). Hence \(g\Gamma g^{-1}=\Lambda\). For \(x\in K\) and every floor \(A\) of \(\cT_n'\) with \(x\in A\) we have \(h(x)\in\Phi_n(A)=g(A)\). So \(g(x)=h(x)\).
\end{proof}

\section{Gluing along a sparse set}\label{sec:gluing}

In this section we prove Theorem~\ref{thm:A}. The first proposition is the counterpart of the extension theorem \cite[Theorem~10.1]{GPS95}, and the second one of \cite[Theorem~4.1]{Put89}; the homomorphism in its proof is the one that Putnam uses there. A homeomorphism \(\pi\) that is given by elements of \(\Gamma\) outside of a sparse set is used in the same way in \cite[Section~5]{MR23}.

\begin{proposition}\label{p:gluing}
Let \(\Gamma\) be a minimal ample group on \(X\), and let \(F\ne0\) be a subgroup of \(\Inf D(\Gamma)\) with a torsion-free quotient \(D(\Gamma)/F\). Let \(Y\) be a compact metrizable totally disconnected space with \(C(Y,\ZZ)\cong F\). There are an ample group \(\Lambda\supseteq\Gamma\) on \(X\), a closed set \(S\subseteq X\) that is sparse for \(\Gamma\), and a \(\pi\in\Lambda\) with \(\pi^2=\id\) and \(\pi(S)=S\) such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(S\) is the disjoint union of a closed set homeomorphic to \(Y\) and its image under \(\pi\);
\item \(\pi(x)\in\Gamma x\) for \(x\notin S\), and \(R_\Lambda\) is generated by \(R_\Gamma\) and the pairs \((x,\pi(x))\), \(x\in S\);
\item \(B(\Lambda)/B(\Gamma)=F\).
\end{enumerate}
\end{proposition}

By (c) \(D(\Lambda)=D(\Gamma)/F\). Since \(F\) consists of infinitesimals, the functions in \(B(\Lambda)\) have the integral \(0\) for all \(\mu\in M(\Gamma)\). So \(M(\Lambda)=M(\Gamma)\), and an element of \(D(\Gamma)\) is positive if and only if its image in \(D(\Lambda)\) is positive.

The idea of the proof is this. We divide \(Y\) into smaller and smaller clopen sets \(y\), and for every \(y\) we construct two clopen sets \(\alpha_y^+\) and \(\alpha_y^-\) whose classes differ by the element of \(F\) that belongs to \(y\). In the next tower partition there are two exceptional towers for every part \(y'\) of \(y\): one has exactly one floor more in \(\alpha_y^+\) than in \(\alpha_y^-\), and the other one has exactly one floor less. All other towers have as many floors in \(\alpha_y^+\) as in \(\alpha_y^-\). So elements of \(\Gamma\) map \(\alpha_y^+\) onto \(\alpha_y^-\), except for one floor of every exceptional tower, and we continue with these floors. In the limit they shrink to the sparse set. That the difference can be made exactly one is the main point. Here we use that \(F\) is free and that \(D(\Gamma)/F\) is torsion-free.

\begin{proof}
Let \(\cY_0=\{Y\},\cY_1,\cY_2,\dots\) be partitions of \(Y\) into finitely many nonempty clopen sets, each of which refines the one before, such that every clopen set is a union of sets of \(\cY_n\) for large \(n\). A set, for example an isolated point, can belong to several of these partitions. We count it as a different element of each of them, so that the objects that we attach to \(y\in\cY_n\) below may depend on \(n\), too. The group \(C(Y,\ZZ)\) is the union of the free abelian groups \(\bigoplus_{y\in\cY_n}\ZZ1_y\), and each of them is a direct summand of the next one. So \(C(Y,\ZZ)\) is a free abelian group. Its rank is the number of the points of \(Y\) if \(Y\) is finite, and it is infinite and countable otherwise. Let \(\iota\) be an isomorphism of \(C(Y,\ZZ)\) onto \(F\). We write \(\iota(y)\) for \(\iota(1_y)\) if \(y\in\cY_n\). So \(\iota(y)\) is the sum of the \(\iota(y')\) with \(y'\in\cY_{n+1}\), \(y'\subseteq y\). Let \(\Gamma=\bigcup_nG(\cT_n)\) as in the definition of ample groups.

\emph{Step 1: the towers.} We construct tower partitions \(\cS_0,\cS_1,\dots\) with \(G(\cS_n)\subseteq\Gamma\), each of which refines the one before, such that \(\cS_{n+1}\) refines \(\cT_n\). For every \(y\in\cY_n\) there will be two towers \(S_y^+\) and \(S_y^-\) in \(\cS_n\), all different from each other, with a floor \(\alpha_y^+\) of \(S_y^+\) and a floor \(\alpha_y^-\) of \(S_y^-\), such that the following holds. First,
\begin{equation}\label{e:alpha}
[\alpha_y^+]-[\alpha_y^-]=\iota(y),\qquad\alpha_{y'}^+\subseteq\alpha_y^+,\quad\alpha_{y'}^-\subseteq\alpha_y^-\quad(y'\in\cY_{n+1},\ y'\subseteq y\in\cY_n).
\end{equation}
Secondly, let \(f_y=1_{\alpha_y^+}-1_{\alpha_y^-}\) for \(y\in\cY_n\). Then for the towers \(T\) of \(\cS_{n+1}\)
\begin{equation}\label{e:balance}
f_y(T)=\begin{cases}1&\text{if }T=S_{y'}^+\text{ with }y'\subseteq y,\\-1&\text{if }T=S_{y'}^-\text{ with }y'\subseteq y,\\0&\text{for all other }T.\end{cases}
\end{equation}

For the start let \(V^+\) and \(V^-\) be two disjoint nonempty clopen sets whose union is not \(X\). By Lemma~\ref{l:basic} (c) there is a nonempty clopen set \(\alpha_Y^-\subseteq V^-\) with \(\mu(\alpha_Y^-)<\mu(V^+)\) for all \(\mu\in M(\Gamma)\), and by (d) there is a clopen set \(\alpha_Y^+\subseteq V^+\) with \([\alpha_Y^+]=[\alpha_Y^-]+\iota(Y)\). The set \(\cS_0\) consists of the towers \(\alpha_Y^+\), \(\alpha_Y^-\) and \(X\setminus(\alpha_Y^+\cup\alpha_Y^-)\) of height \(1\).

Let \(\cS_n\) be constructed. We choose an \(m\ge n\) such that \(\cT_m\) refines \(\cS_n\), and a floor \(A_T\) in every \(T\in\cT_m\). For \(T\in\cT_m\) let \(f(T)\in\ZZ^{\cY_n}\) be the vector with the coordinates \(f_y(T)\), \(y\in\cY_n\), and let \((e_y)\) be the unit vectors. We claim that for every \(y\in\cY_n\) there are positive integers \(t^+_{y,T}\) and \(t^-_{y,T}\) with
\begin{equation}\label{e:types}
\sum_{T\in\cT_m}t^+_{y,T}\,f(T)=e_y,\qquad\sum_{T\in\cT_m}t^-_{y,T}\,f(T)=-e_y .
\end{equation}

First, the vectors \(f(T)\) generate the group \(\ZZ^{\cY_n}\). For otherwise there are a prime number \(p\) and integers \(c_y\), not all divisible by \(p\), such that \(\sum_yc_yf_y(T)\) is divisible by \(p\) for all \(T\in\cT_m\). By Lemma~\ref{l:basic} (a) \(\sum_yc_yf_y\) is then equal to \(p\,v\) up to an element of \(B(\Gamma)\), where \(v\in C(X,\ZZ)\) is the sum of the functions \(p^{-1}\sum_yc_yf_y(T)\,1_{A_T}\). So \(p[v]=\sum_yc_y\iota(y)\in F\). Since \(D(\Gamma)/F\) is torsion-free, \([v]=\iota(w)\) with \(w\in C(Y,\ZZ)\), and \(pw=\sum_yc_y1_y\). Hence \(p\) divides all \(c_y\), a contradiction. Secondly, by \eqref{e:alpha} we have \(\int f_y\,d\mu=0\) for \(\mu\in M(\Gamma)\), that is, \(\sum_T\mu(A_T)f(T)=0\). So the linear system \(\sum_Tw_Tf(T)=0\) with integral coefficients has a solution with positive real numbers \(w_T\), and hence also one with positive integers \(w_T\). If \(\sum_Tt_Tf(T)=\pm e_y\) with integers \(t_T\), then we add a large multiple of this solution. This proves the claim.

By Lemma~\ref{l:basic} (c) there is a nonempty clopen set \(\beta\) that is so small that for all \(T\in\cT_m\) and \(\mu\in M(\Gamma)\) the number \(\sum(t^+_{y,T}+t^-_{y,T})\,\mu(\beta)\) is less than \(\mu(A_T)\); here the sum runs over all \(y'\in\cY_{n+1}\), and \(y\in\cY_n\) is the set with \(y'\subseteq y\). For \(y'\in\cY_{n+1}\) let
\[
c_{y'}^-=[\beta],\qquad c_{y'}^+=[\beta]+\iota(y').
\]
The integrals of all these classes are \(\mu(\beta)\). So by Lemma~\ref{l:basic} (d) we can choose disjoint clopen subsets of \(A_T\), one after the other, namely for every \(y'\subseteq y\) as above \(t^+_{y,T}\) sets of the class \(c_{y'}^+\) and \(t^-_{y,T}\) sets of the class \(c_{y'}^-\). They do not fill \(A_T\). Let \(A_T^\circ\) be the rest, and let \(T^\circ\) be the tower with the floor \(A_T^\circ\) that is obtained by cutting \(T\). For given \(y'\) all chosen sets of the class \(c_{y'}^+\), in all \(A_T\), are carried into each other by elements of \(\Gamma\), by Lemma~\ref{l:basic} (b). Together with the tower maps of \(\cT_m\) these elements define one tower \(S_{y'}^+\), whose floors are the images of these sets under the tower maps of the \(T\in\cT_m\). In the same way we get \(S_{y'}^-\) from the sets of the class \(c_{y'}^-\). The towers \(S_{y'}^\pm\) and \(T^\circ\) form a tower partition \(\cS'\) that refines \(\cT_m\), and \(G(\cS')\subseteq\Gamma\).

For \(y\in\cY_n\) let \(g_y=\sum_{T\in\cT_m}f_y(T)\,1_{A_T^\circ}\). By \eqref{e:types} and \eqref{e:alpha}
\[
[g_y]=\sum_Tf_y(T)[A_T]-\sum_{y'\subseteq y}(c_{y'}^+-c_{y'}^-)=[f_y]-\sum_{y'\subseteq y}\iota(y')=0 .
\]
So by Lemma~\ref{l:basic} (a) there is an \(l\) such that \(\cT_l\) refines \(\cS'\) and \(g_y(T')=0\) for all \(T'\in\cT_l\) and \(y\in\cY_n\). Let \(\cS_{n+1}\) consist of the towers \(S_{y'}^+\) and \(S_{y'}^-\), \(y'\in\cY_{n+1}\), and of the towers that are formed by the floors of \(T'\) outside of the \(S_{y'}^\pm\), for every \(T'\in\cT_l\) that has such floors. This is a tower partition that refines \(\cT_m\), and \(G(\cS_{n+1})\subseteq\Gamma\).

We verify \eqref{e:balance}. The floors of \(T'\in\cT_l\) outside of the \(S_{y'}^\pm\) form copies of the towers \(T^\circ\), and the number of the copies of \(T^\circ\) is the number of the floors of \(T'\) in \(A_T^\circ\). So the value of \(f_y\) at this tower is \(g_y(T')=0\). The tower \(S_{y'}^+\) with \(y'\subseteq z\in\cY_n\) is composed of \(t^+_{z,T}\) copies of every \(T\in\cT_m\), and so \(f_y(S_{y'}^+)\) is the coordinate of \(e_z\) with the number \(y\). The same holds for \(S_{y'}^-\) and \(-e_z\). By \eqref{e:balance} \(S_{y'}^+\) has a floor in \(\alpha_y^+\) if \(y'\subseteq y\), and \(S_{y'}^-\) has one in \(\alpha_y^-\). We take these floors for \(\alpha_{y'}^+\) and \(\alpha_{y'}^-\). Their classes are \(c_{y'}^+\) and \(c_{y'}^-\), and \eqref{e:alpha} follows.

\emph{Step 2: the homeomorphism \(\pi\).} For \(y\in\cY_n\) let \(\dot\alpha_y^+\) be the set \(\alpha_y^+\) without the sets \(\alpha_{y'}^+\), \(y'\in\cY_{n+1}\), \(y'\subseteq y\), and let \(\dot\alpha_y^-\) be defined in the same way. By \eqref{e:balance} every tower of \(\cS_{n+1}\) has as many floors in \(\dot\alpha_y^+\) as in \(\dot\alpha_y^-\). So there is a \(\gamma_y\in G(\cS_{n+1})\) with \(\gamma_y(\dot\alpha_y^+)=\dot\alpha_y^-\).

The floors of the \(\cS_n\) generate the topology of \(X\). So for \(z\in Y\) the decreasing sequence of the sets \(\alpha_y^+\) with \(z\in y\in\cY_n\) has exactly one common point \(s^+(z)\), and in the same way we get \(s^-(z)\). The maps \(s^+\) and \(s^-\) are homeomorphisms of \(Y\) onto the disjoint closed sets \(S^+=\bigcap_n\bigcup_{y\in\cY_n}\alpha_y^+\) and \(S^-=\bigcap_n\bigcup_{y\in\cY_n}\alpha_y^-\). The set \(\alpha_Y^+\) is the disjoint union of \(S^+\) and all \(\dot\alpha_y^+\). Let
\[
\pi(x)=\gamma_y(x)\ \text{ for }x\in\dot\alpha_y^+,\qquad\pi(s^+(z))=s^-(z)\ \text{ for }z\in Y .
\]
This is a bijection of \(\alpha_Y^+\) onto \(\alpha_Y^-\) that maps \(\alpha_y^+\) onto \(\alpha_y^-\) for every \(y\in\cY_n\) and every \(n\). So it is a homeomorphism. We extend it to a homeomorphism \(\pi\) of \(X\) with \(\pi^2=\id\) that is the identity outside of \(\alpha_Y^+\cup\alpha_Y^-\). Let \(S=S^+\cup S^-\). This gives (a).

The set \(S\) is sparse for \(\Gamma\). For let \(x\) and \(x'\) be points of \(S\) in the same orbit. For every \(n\) there are \(y_n,y_n'\in\cY_n\) and signs with \(x\in\alpha_{y_n}^\pm\) and \(x'\in\alpha_{y'_n}^\pm\). For large \(n\) the points \(x\) and \(x'\) lie in the same fibre of \(\cS_n\), and so these two floors belong to the same tower. Hence the signs are equal and \(y_n=y'_n\) for all large \(n\), and \(x=x'\).

\emph{Step 3: the group \(\Lambda\).} Let \(\cU_n\) be the tower partition that we get from \(\cS_n\) if we join \(S_y^+\) and \(S_y^-\) by the map \(\pi:\alpha_y^+\to\alpha_y^-\) to one tower, for every \(y\in\cY_n\). Then \(\cU_{n+1}\) refines \(\cU_n\). For this we only have to consider the map \(\pi:\alpha_y^+\to\alpha_y^-\) on a floor \(A\subseteq\alpha_y^+\) of \(\cS_{n+1}\). If \(A=\alpha_{y'}^+\) with \(y'\in\cY_{n+1}\), then \(\pi:\alpha_{y'}^+\to\alpha_{y'}^-\) is a tower map of \(\cU_{n+1}\). Otherwise \(A\subseteq\dot\alpha_y^+\), and \(\pi=\gamma_y\) is a tower map of \(\cS_{n+1}\) on \(A\). So \(\Lambda=\bigcup_nG(\cU_n)\) is an ample group, and it contains \(\Gamma=\bigcup_nG(\cS_n)\) and \(\pi\in G(\cU_0)\). It is generated as a full group by \(\Gamma\) and \(\pi\).

Hence \(R_\Lambda\) is generated by \(R_\Gamma\) and the pairs \((x,\pi(x))\) with \(x\in\alpha_Y^+\). For \(x\notin S^+\) the point \(\pi(x)=\gamma_y(x)\) belongs to the orbit \(\Gamma x\). This proves (b). In the same way \(B(\Lambda)\) is generated by \(B(\Gamma)\) and the functions \(1_A-1_{\pi(A)}\) with clopen \(A\subseteq\alpha_Y^+\). Such a set \(A\) is a union of floors of \(\cS_n\) for some \(n\). A floor of \(\cS_n\) in \(\alpha_Y^+\) is one of the sets \(\alpha_y^+\), \(y\in\cY_n\), or it is contained in some \(\dot\alpha_y^+\) with \(y\in\cY_k\), \(k<n\). In the second case \(\pi\) coincides on it with an element of \(\Gamma\). So \(B(\Lambda)/B(\Gamma)\) is generated by the classes \([\alpha_y^+]-[\alpha_y^-]=\iota(y)\), \(y\in\cY_n\), \(n\ge0\), and this is \(F\).
\end{proof}

The proof shows that \(C(Y,\ZZ)\) is a free abelian group for every compact metrizable totally disconnected space \(Y\). If \(F\) is free of infinite rank, then we can take any infinite \(Y\), because all free abelian groups of countable infinite rank are isomorphic. Now we show that only groups of this form can be removed.

\begin{proposition}\label{p:free}
Let \(\Gamma\subseteq\Lambda\) be ample groups on \(X\), where \(\Gamma\) is minimal and \(\Lambda\) arises from \(\Gamma\) by gluing orbits in pairs along a sparse closed set \(S\), and let \(\pi\) be as in the definition. Then \(S\) is the disjoint union of a closed set \(S^+\) and \(\pi(S^+)\), and \(B(\Lambda)/B(\Gamma)\) is isomorphic to \(C(S^+,\ZZ)\) and contained in \(\Inf D(\Gamma)\).
\end{proposition}

\begin{proof}
Every point of \(S\) has a neighbourhood in \(S\) that is clopen in \(S\) and disjoint from its image under \(\pi\). Finitely many of them cover \(S\), and from these one gets a clopen subset \(S^+\) of \(S\) with \(S=S^+\sqcup\pi(S^+)\).

\emph{The elements of \(\Lambda\).} For \(x\notin S\) let \(\pi(x)=\gamma x\) with \(\gamma\in\Gamma\). Since the set of the fixed points of \(\gamma^{-1}\pi\in\Lambda\) is clopen, \(\pi\) coincides with \(\gamma\) near \(x\). Now let \(\lambda\in\Lambda\) and \(x\in X\). Since \(S\) is sparse, an orbit of \(\Lambda\) is an orbit of \(\Gamma\), or it is the union \(\Gamma s\cup\Gamma\pi(s)\) for an \(s\in S\). So we have \(\lambda(x)=\gamma x\) or \(\lambda(x)=\gamma'\pi\gamma x\) with \(\gamma,\gamma'\in\Gamma\) and \(\gamma x\in S\), and \(\lambda\) coincides near \(x\) with \(\gamma\) or with \(\gamma'\pi\gamma\).

\emph{A homomorphism.} It follows that \(B(\Lambda)\) is generated by \(B(\Gamma)\) and by the functions \(1_A-1_{\pi(A)}\) with clopen sets \(A\). Here it is enough to take sets \(A\) that do not meet \(\pi(S^+)\), because \(S^+\) and \(\pi(S^+)\) are disjoint and the function of \(\pi(A)\) is the negative of the function of \(A\). If such a set \(A\) does not meet \(S\) at all, then \(1_A-1_{\pi(A)}\in B(\Gamma)\). So the class \([A]-[\pi(A)]\) in \(D(\Gamma)\) depends only on \(A\cap S^+\). Every clopen subset of \(S^+\) has the form \(A\cap S^+\) with a clopen set \(A\) that does not meet \(\pi(S^+)\), and for disjoint subsets we can take disjoint sets \(A\). So there is a homomorphism of \(C(S^+,\ZZ)\) onto \(B(\Lambda)/B(\Gamma)\) that maps \(1_{A\cap S^+}\) to \([A]-[\pi(A)]\). By Lemma~\ref{l:sparse} (b) sparse sets have the measure \(0\) for all \(\mu\in M(\Gamma)\), and outside of \(S\) the homeomorphism \(\pi\) coincides locally with elements of \(\Gamma\). So \(\mu(\pi(A))=\mu(A)\), and these classes are infinitesimal.

\emph{It is injective.} Let \(u=\sum_ic_i(1_{A_i}-1_{\pi(A_i)})\), with integers \(c_i\) and clopen sets \(A_i\) that do not meet \(\pi(S^+)\), belong to \(B(\Gamma)\), and let \(x\in S^+\). We have to show that \(\sum_ic_i1_{A_i}(x)=0\). We write \(u\) as a combination of finitely many functions \(1_C-1_{\gamma C}\) with \(\gamma\in\Gamma\), and we choose a tower partition \(\cU\) with \(G(\cU)\subseteq\Lambda\) such that \(G(\cU)\) contains \(\pi\) and these \(\gamma\). Let \(O\) be the intersection of \(\Gamma x\) with the fibre of \(\cU\) through \(x\). It is a finite set. The elements \(\gamma\) map \(O\) onto itself, and so the sum of the values of \(u\) on \(O\) is \(0\). On the other hand \(x\) is the only point of \(O\) in \(S\). So \(\pi\) maps \(O\setminus\{x\}\) onto itself, and the sum of the values of \(1_{A_i}-1_{\pi(A_i)}\) on this set is \(0\). Since \(\pi(x)\notin A_i\), the value at \(x\) is \(1_{A_i}(x)\). Hence \(\sum_ic_i1_{A_i}(x)=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
If \(\Lambda\) arises from \(\Gamma\) by gluing orbits in pairs along \(S\), then by Proposition~\ref{p:free} \(F=B(\Lambda)/B(\Gamma)\cong C(S^+,\ZZ)\), and this is a free abelian group. Conversely, let \(F\) be free, and let \(Y\) be a compact metrizable totally disconnected space with \(C(Y,\ZZ)\cong F\); there is one, a set with \(r\) points or any infinite one. Then Proposition~\ref{p:gluing} gives \(\Lambda\), \(S\) and \(\pi\) as in the definition; \(\pi\) has no fixed points in \(S\), because \(S\) is the disjoint union of \(S^+\) and \(\pi(S^+)\).
\end{proof}

\begin{example}\label{x:divisible}
Let \(\Gamma\) be a minimal ample group with \(\Inf D(\Gamma)\cong\mathbb Q\). Such groups exist by Lemma~\ref{l:cover} below, for example with \(D(\Gamma)=\ZZ[\frac12]\oplus\mathbb Q\), ordered by the first coordinate. If \(\Lambda\supseteq\Gamma\) arises from \(\Gamma\) by gluing orbits in pairs along a sparse closed set \(S\), then \(F=B(\Lambda)/B(\Gamma)\) is a free abelian group in \(\mathbb Q\) for which \(\mathbb Q/F\) is torsion-free. So \(F=0\) and \(S=\emptyset\), and by the proof of Proposition~\ref{p:free} the elements of \(\Lambda\) coincide locally with elements of \(\Gamma\). Hence \(\Lambda=\Gamma\).

This does not contradict Theorem~\ref{thm:B}. If \(K\ne\emptyset\) is a closed set that is sparse for \(\Gamma\) and \(\sigma\) is a homeomorphism of \(K\) with \(\sigma^2=\id\) and without fixed points, then the relation that is generated by \(R_\Gamma\) and the pairs \((x,\sigma(x))\) is the orbit relation of an ample group that is conjugate to \(\Gamma\). But no such group contains \(\Gamma\) together with an involution that extends \(\sigma\) and respects the orbits of \(\Gamma\) outside of \(K\).
\end{example}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:proof}

\subsection{Two lemmas}

\begin{lemma}\label{l:room}
Let \(\Gamma\) be a minimal ample group on \(X\), let \(S\subseteq X\) be a closed set that is sparse for \(\Gamma\), and let \(Q\) be a compact metrizable totally disconnected space. There is a closed set \(Q'\subseteq X\setminus S\) homeomorphic to \(Q\) such that \(S\cup Q'\) is sparse for \(\Gamma\).
\end{lemma}

\begin{proof}
First we show that there is a sparse closed set that is a Cantor set. We construct tower partitions \(\cS_n\) with \(G(\cS_n)\subseteq\Gamma\), each of which refines the one before, such that \(\cS_{n+1}\) refines \(\cT_n\), where \(\Gamma=\bigcup_nG(\cT_n)\), and for every word \(w\) of length \(n\) in the letters \(0\) and \(1\) a floor \(\alpha_w\) of \(\cS_n\), such that different words of length \(n\) belong to different towers and \(\alpha_{w0}\cup\alpha_{w1}\subseteq\alpha_w\). Let \(\cS_n\) be given. By Lemma~\ref{l:basic} (c) there is an \(m\ge n\) such that \(\cT_m\) refines \(\cS_n\) and every tower of \(\cT_m\) has a floor in each \(\alpha_w\). We cut its towers until there are at least \(2^{n+1}\) of them, and we take different towers for the words of length \(n+1\) and suitable floors in them. The set \(\bigcap_n\bigcup_{|w|=n}\alpha_w\) is a Cantor set, and it is sparse, as in the proof of Proposition~\ref{p:gluing}.

Every compact metrizable totally disconnected space is homeomorphic to a closed subset of a Cantor set. So there is a sparse closed set \(S_1\sqcup Q_1\) with \(S_1\cong S\) and \(Q_1\cong Q\). By Theorem~\ref{t:krieger} with \(\Lambda=\Gamma\) and \(\theta=\id\) there is a homeomorphism \(g\) of \(X\) with \(g\Gamma g^{-1}=\Gamma\) and \(g(S_1)=S\). We take \(Q'=g(Q_1)\).
\end{proof}

That the group \(E\) in the following lemma is a simple dimension group and has the infinitesimals described there is \cite[Lemma~5.3]{GPS95}. We include the proof.

\begin{lemma}\label{l:cover}
Let \(\Gamma\) be a minimal ample group on \(X\), let \(G=D(\Gamma)/\Inf D(\Gamma)\) with the images of the positive elements as positive elements, let \(E\) be a countable torsion-free abelian group and \(q\) a homomorphism of \(E\) onto \(G\), and let \(u\in E\) be an element for which \(q(u)\) is the image of \([X]\). There are a minimal ample group \(\Gamma_E\) on a Cantor set \(X_E\) and an isomorphism of \(D(\Gamma_E)\) onto \(E\) that carries \([X_E]\) into \(u\) and under which \(d\in D(\Gamma_E)\) is positive if and only if its image \(e\in E\) satisfies \(q(e)>0\), and infinitesimal if and only if \(q(e)=0\).
\end{lemma}

\begin{proof}
Let \(E^+\) consist of \(0\) and all \(e\in E\) with \(q(e)>0\). Then \(E\) is an ordered group, \(ne\in E^+\) with \(n\ge1\) implies \(e\in E^+\), and for all \(e,e'\in E^+\setminus\{0\}\) there is an \(n\) with \(ne-e'\in E^+\), because the integrals of a positive element of \(D(\Gamma)\) have a positive lower bound on \(M(\Gamma)\). Moreover \(E\) has the interpolation property: if \(a_1,a_2\le b_1,b_2\) in \(E\), then there is a \(c\in E\) with \(a_1,a_2\le c\le b_1,b_2\). This is clear if \(a_i=b_j\) for some \(i\) and \(j\). Otherwise \(q(b_j-a_i)>0\) for all \(i\) and \(j\), and it is enough to find a \(c\in E\) with \(q(c-a_i)>0\) and \(q(b_j-c)>0\). So let \(f_i,h_j\in C(X,\ZZ)\) be functions whose classes in \(G\) are \(q(a_i)\) and \(q(b_j)\). There is a clopen set \(U\ne\emptyset\) with \(\mu(U)<\int(h_j-f_i)\,d\mu\) for all \(\mu\in M(\Gamma)\) and all \(i,j\). By Lemma~\ref{l:basic} (c) and (d) we have \(h_j(T)-f_i(T)>1_U(T)\ge1\) for all \(i,j\) and all towers \(T\) of a suitable \(\cT_n\). So there are integers \(c_T\) with \(f_i(T)<c_T<h_j(T)\), and the class of \(\sum_Tc_T1_{A_T}\), where \(A_T\) is a floor of \(T\), lies strictly between the \(q(a_i)\) and the \(q(b_j)\).

By the theorem of Effros, Handelman and Shen \cite[Theorem~2.2]{EHS80} the ordered group \(E\) is the direct limit of a sequence of groups \(\ZZ^{k_0}\to\ZZ^{k_1}\to\cdots\) with the usual order, whose maps are given by matrices of nonnegative integers. One can arrange that \(k_0=1\) and that the image of \(1\in\ZZ\) in \(E\) is \(u\) \cite[Theorem~2.12]{Put10}. Every element of \(E^+\setminus\{0\}\) is an order unit, and so we can pass to a subsequence such that all entries of the matrices are positive \cite[Theorem~2.14]{Put10}. By Lemma~\ref{l:basic} (c) there is for every \(e\in E^+\setminus\{0\}\) an \(e'\in E^+\setminus\{0\}\) with \(e-2e'\in E^+\). If \(e\) is the image of a basis vector of \(\ZZ^{k_i}\), then \(e'\) is represented in a later group by a vector whose coordinates are all positive. So we can pass to a further subsequence such that all entries of the matrices are at least \(2\). These matrices are the incidence matrices of a Bratteli diagram. Let \(X_E\) be the space of its infinite paths. It is a Cantor set. For \(n\ge0\) let \(\cT_n\) be the tower partition with one tower for every vertex of the level \(n\): its floors are the sets of all paths with a given initial segment that ends at this vertex, and its tower maps exchange the initial segments. Then \(\Gamma_E=\bigcup_nG(\cT_n)\) is a minimal ample group, and by Lemma~\ref{l:basic} (a) the map \(f\mapsto(f(T))_{T\in\cT_n}\) gives an isomorphism of \(D(\Gamma_E)\) onto the direct limit \(E\) that carries \([X_E]\) into \(u\) and \(D(\Gamma_E)^+\) onto \(E^+\). An element \(d\) of \(D(\Gamma_E)\) is infinitesimal if and only if \([X_E]+nd>0\) for all \(n\in\ZZ\). For the corresponding \(e\in E\) this means that \(q(u)+nq(e)>0\) for all \(n\), that is, \(q(e)=0\), because the only infinitesimal element of \(G\) is \(0\).
\end{proof}

\subsection{The proof}

For \(i=1,2\) let \(\Gamma_i\), \(K_i\), \(\sigma_i\) and \(R_i\) be as in Theorem~\ref{thm:B}. Let \(G_i\) be the ordered group \(D(\Gamma_i)/\Inf D(\Gamma_i)\) with the image of \([X_i]\) as unit. It is the quotient of \(C(X_i,\ZZ)\) by the functions with the integral \(0\) for all \(\mu\in M(\Gamma_i)\), and the class of \(f\) is positive if and only if \(\int f\,d\mu>0\) for all these \(\mu\). So the homeomorphism of \(X_1\) onto \(X_2\) in the hypothesis gives an isomorphism of \(G_1\) onto \(G_2\), and we identify both with one ordered group \(G\). Let \(p_i:D(\Gamma_i)\to G\) be the quotient maps.

\emph{The common group.} Let \(H\) be the group of all \((d_1,d_2)\in D(\Gamma_1)\oplus D(\Gamma_2)\) with \(p_1(d_1)=p_2(d_2)\). It is countable. We choose a free abelian group \(E\) of countable rank and a homomorphism of \(E\) onto \(H\) whose kernel has infinite rank. The coordinates give homomorphisms \(q_i\) of \(E\) onto \(D(\Gamma_i)\) with \(p_1q_1=p_2q_2\), and we call this homomorphism \(q:E\to G\). Let \(u\in E\) be an element with \(q_i(u)=[X_i]\) for \(i=1,2\). Let \(\Gamma_E\) be the ample group on \(X_E\) in Lemma~\ref{l:cover} for \(q\) and \(u\). We identify \(D(\Gamma_E)\) with \(E\). The group \(F_i=\ker q_i\) is a subgroup of a free abelian group. So it is a free abelian group, it has infinite rank, it consists of infinitesimals because \(q(F_i)=0\), and \(E/F_i\cong D(\Gamma_i)\) is torsion-free.

\emph{The common shape.} We have \(K_i=L_i\sqcup\sigma_i(L_i)\) with a closed set \(L_i\), because \(K_i\) is totally disconnected and \(\sigma_i\) has no fixed points. Let \(C\) be a Cantor set, and let \(Y_1=C\sqcup L_2\) and \(Y_2=C\sqcup L_1\). The groups \(C(Y_i,\ZZ)\) and \(F_i\) are isomorphic, because both are free abelian groups of countable infinite rank. So Proposition~\ref{p:gluing} for \(\Gamma_E\), \(F_i\) and \(Y_i\) gives an ample group \(\Lambda_i\) on \(X_E\), a closed set \(S_i\) that is sparse for \(\Gamma_E\) and a homeomorphism \(\pi_i\) of \(S_i\). Here \(D(\Lambda_i)=E/F_i\), and \(q_i\) defines an isomorphism of \(D(\Lambda_i)\) onto \(D(\Gamma_i)\) that respects the units. It respects the order: for \(e\in E\) the class of \(e\) in \(D(\Lambda_i)\) is positive if and only if \(q(e)=p_i(q_i(e))>0\), and this is the case if and only if \(q_i(e)>0\) in \(D(\Gamma_i)\).

\emph{The given gluing.} By Lemma~\ref{l:room} there are a closed set \(K_i'\subseteq X_E\setminus S_i\) for which \(S_i\cup K_i'\) is sparse for \(\Gamma_E\) and a homeomorphism \(h_i\) of \(K_i\) onto \(K_i'\). The orbits of \(\Gamma_E\) through the points of \(K_i'\) do not meet \(S_i\). So they are also orbits of \(\Lambda_i\), and \(K_i'\) is sparse for \(\Lambda_i\). By Theorem~\ref{t:krieger}, applied to the inverse of the isomorphism of \(D(\Lambda_i)\) onto \(D(\Gamma_i)\), there is a homeomorphism \(g_i\) of \(X_i\) onto \(X_E\) with \(g_i\Gamma_ig_i^{-1}=\Lambda_i\) and \(g_i|_{K_i}=h_i\). It carries \(R_i\) onto the relation \(R_i'\) that is generated by \(R_{\Lambda_i}\) and the pairs \((h_i(x),h_i(\sigma_i(x)))\), \(x\in K_i\). Let \(\varrho_i\) be the homeomorphism of \(S_i\cup K_i'\) that is equal to \(\pi_i\) on \(S_i\) and to \(h_i\sigma_ih_i^{-1}\) on \(K_i'\). Then \(R_i'\) is generated by \(R_{\Gamma_E}\) and the pairs \((x,\varrho_i(x))\), \(x\in S_i\cup K_i'\).

\emph{The end.} The set \(S_i\cup K_i'\) is the disjoint union of a closed set \(Z_i\) and \(\varrho_i(Z_i)\), where \(Z_1\cong Y_1\sqcup L_1=C\sqcup L_2\sqcup L_1\) and \(Z_2\cong Y_2\sqcup L_2=C\sqcup L_1\sqcup L_2\). So \(Z_1\cong Z_2\), and there is a homeomorphism \(h\) of \(S_1\cup K_1'\) onto \(S_2\cup K_2'\) with \(h\varrho_1=\varrho_2h\). By Theorem~\ref{t:krieger} with \(\Gamma=\Lambda=\Gamma_E\) and \(\theta=\id\) it extends to a homeomorphism \(g\) of \(X_E\) with \(g\Gamma_Eg^{-1}=\Gamma_E\). This homeomorphism carries \(R_1'\) onto \(R_2'\). Hence \(g_0=g_2^{-1}gg_1\) carries the classes of \(R_1\) onto the classes of \(R_2\).

\emph{Uniform limits.} Let \(\chi\) be the homeomorphism of \(X_1\) onto \(X_2\) that is given in the theorem; it was used for the identification of \(G_1\) with \(G_2\). We show that \(\mu(g_0(A))=\mu(\chi(A))\) for all clopen \(A\subseteq X_1\) and all \(\mu\in M(\Gamma_2)\). Let \(e\in E\) be the class of \(g_1(A)\) in \(D(\Gamma_E)\). By the choice of \(g_1\) we have \(q_1(e)=[A]\). By the choice of \(g\) the set \(g(g_1(A))\) has the class \(e\), too, and by the choice of \(g_2\) we have \(q_2(e)=[g_0(A)]\). So \(p_2[g_0(A)]=q(e)=p_1[A]\), and this is \(p_2[\chi(A)]\) by the identification of \(G_1\) with \(G_2\). This proves the claim. Now let \(A_1,\dots,A_m\) be a partition of \(X_1\) into nonempty clopen sets. By Lemma~\ref{l:equal} there is a homeomorphism \(\gamma\) of \(X_2\) with \(\gamma(g_0(A_j))=\chi(A_j)\) for all \(j\) and \(\gamma(x)\in\Gamma_2x\) for all \(x\). It carries every class of \(R_2\) onto itself. So \(\gamma g_0\) carries the classes of \(R_1\) onto the classes of \(R_2\), and \(\gamma g_0(A_j)=\chi(A_j)\) for all \(j\). \qed

\section{Minimal homeomorphisms}\label{sec:homeo}

We prove Theorem~\ref{thm:C}. Let \(\varphi\) be a minimal homeomorphism of a Cantor set \(X\), and let \(x\in X\). The following construction is well known, see \cite{Put89,GPS95}. For a clopen set \(U\ne\emptyset\) finitely many sets \(\varphi^{-k}(U)\), \(k\ge1\), cover \(X\), because the closed set of the limit points of \((\varphi^k(z))_{k\ge1}\) is invariant and hence equal to \(X\) for every \(z\in X\). For \(k\ge1\) let \(U_k\) be the set of all \(z\in U\) with \(\varphi^k(z)\in U\) and \(\varphi^j(z)\notin U\) for \(0<j<k\). It is clopen, and only finitely many \(U_k\) are not empty. The sets \(\varphi^j(U_k)\), \(0\le j<k\), form a partition of \(X\). So we have a tower partition: for every \(k\) with \(U_k\ne\emptyset\) there is a tower with these floors, and the powers of \(\varphi\) are its tower maps. The union of the lowest floors is \(U\), and the union of the highest floors is \(\varphi^{-1}(U)\).

Let \(U^0\supseteq U^1\supseteq\cdots\) be clopen neighbourhoods of \(x\) whose intersection is \(\{x\}\). Since \(U^{n+1}\subseteq U^n\), the piece of an orbit between two visits to \(U^{n+1}\) is composed of pieces between visits to \(U^n\). So if we cut the towers that belong to \(U^n\) into sufficiently small pieces, for \(n=0,1,\dots\) one after the other, then we get tower partitions \(\cT_0,\cT_1,\dots\), each of which refines the one before, such that every clopen set is a union of floors of \(\cT_n\) for large \(n\). Let \(\Gamma=\bigcup_nG(\cT_n)\).

If \(z\ne\varphi^{-1}(x)\), then \(z\notin\varphi^{-1}(U^n)\) for large \(n\), so that \(z\) and \(\varphi(z)\) lie in the same fibre of \(\cT_n\). So \(R_\varphi\) is generated by \(R_\Gamma\) and the pair \((\varphi^{-1}(x),x)\). The fibre of \(\cT_n\) that contains \(x\) consists of points \(\varphi^j(x)\) with \(j\ge0\), because \(x\) lies in a lowest floor. Since \(\varphi\) has no periodic points, \(\varphi^{-1}(x)\) does not belong to the orbit \(\Gamma x\). It follows that \(\Gamma x=\{\varphi^j(x):j\ge0\}\) and \(\Gamma\varphi^{-1}(x)=\{\varphi^j(x):j<0\}\), and that the other orbits of \(\Gamma\) are orbits of \(\varphi\). All these sets are dense; for the half-orbits this is the remark on limit points above, applied to \(\varphi\) and to \(\varphi^{-1}\). So \(\Gamma\) is minimal, and \(\{x,\varphi^{-1}(x)\}\) is sparse for \(\Gamma\).

We have \(M(\varphi)=M(\Gamma)\). It is clear that \(M(\varphi)\subseteq M(\Gamma)\). Let \(\mu\in M(\Gamma)\), and let \(A\) be a clopen set. The set \(A\setminus\varphi^{-1}(U^n)\) does not meet the highest floors of \(\cT_n\), and on every other floor \(\varphi\) is a tower map. So \(\mu(\varphi(A\setminus\varphi^{-1}(U^n)))=\mu(A\setminus\varphi^{-1}(U^n))\). By Lemma~\ref{l:basic} (c) points have the measure \(0\), and so \(\mu(U^n)\) and \(\mu(\varphi^{-1}(U^n))\) converge to \(0\). Hence \(\mu(\varphi(A))=\mu(A)\).

Now let \(\psi\) be a minimal homeomorphism of a Cantor set \(Y\). If a homeomorphism carries \(M(\varphi)\) onto \(M(\psi)\), then we apply Theorem~\ref{thm:B} to the groups that belong to \(\varphi\) and \(\psi\) as above and to the involutions that exchange \(x\) with \(\varphi^{-1}(x)\), and a point \(y\in Y\) with \(\psi^{-1}(y)\). It follows that \(R_\varphi\cong R_\psi\), and that the given homeomorphism is a uniform limit of orbit equivalences. Conversely, let \(h\) be a homeomorphism of \(X\) onto \(Y\) that carries the orbits of \(\varphi\) onto the orbits of \(\psi\), and let \(\varphi'=h^{-1}\psi h\). Then \(X\) is the disjoint union of the closed sets \(A_k=\{z:\varphi'(z)=\varphi^k(z)\}\), \(k\in\ZZ\). So for \(\mu\in M(\varphi)\) and every Borel set \(A\) we have \(\mu(\varphi'(A))=\sum_k\mu(\varphi^k(A\cap A_k))=\mu(A)\). Hence \(M(\varphi)\subseteq M(\varphi')\), and by symmetry the two sets are equal. This means that \(h\) carries \(M(\varphi)\) onto \(M(\psi)\). \qed


\begin{thebibliography}{99}
\bibitem{EHS80}
E. G. Effros, D. E. Handelman and C.-L. Shen, \emph{Dimension groups and their affine representations}, Amer. J. Math. \textbf{102} (1980), 385--407,
\href{https://doi.org/10.2307/2374244}{doi:10.2307/2374244}.

\bibitem{ELN26}
G. A. Elliott, C. G. Li and Z. Niu, \emph{Extensions with an AF ideal and a real-rank-zero A\(\mathbb T\) quotient. II. Dynamical realization and orbit equivalence}, preprint, December 2026,
\href{https://arxiv.org/abs/2612.40196}{arXiv:2612.40196}.

\bibitem{GMPS08}
T. Giordano, H. Matui, I. F. Putnam and C. F. Skau, \emph{The absorption theorem for affable equivalence relations}, Ergodic Theory Dynam. Systems \textbf{28} (2008), 1509--1531,
\href{https://doi.org/10.1017/S0143385707000946}{doi:10.1017/S0143385707000946}, \href{https://arxiv.org/abs/0705.3270}{arXiv:0705.3270}.

\bibitem{GMPS10}
T. Giordano, H. Matui, I. F. Putnam and C. F. Skau, \emph{Orbit equivalence for Cantor minimal \(\ZZ^d\)-systems}, Invent. Math. \textbf{179} (2010), 119--158,
\href{https://doi.org/10.1007/s00222-009-0213-7}{doi:10.1007/s00222-009-0213-7}, \href{https://arxiv.org/abs/0810.3957}{arXiv:0810.3957}.

\bibitem{GPS95}
T. Giordano, I. F. Putnam and C. F. Skau, \emph{Topological orbit equivalence and \(C^*\)-crossed products}, J. Reine Angew. Math. \textbf{469} (1995), 51--111,
\href{https://doi.org/10.1515/crll.1995.469.51}{doi:10.1515/crll.1995.469.51}.

\bibitem{GPS99}
T. Giordano, I. F. Putnam and C. F. Skau, \emph{Full groups of Cantor minimal systems}, Israel J. Math. \textbf{111} (1999), 285--320,
\href{https://doi.org/10.1007/BF02810689}{doi:10.1007/BF02810689}.

\bibitem{GPS04}
T. Giordano, I. F. Putnam and C. F. Skau, \emph{Affable equivalence relations and orbit structure of Cantor dynamical systems}, Ergodic Theory Dynam. Systems \textbf{24} (2004), 441--475,
\href{https://doi.org/10.1017/S014338570300066X}{doi:10.1017/S014338570300066X}.

\bibitem{GW95}
E. Glasner and B. Weiss, \emph{Weak orbit equivalence of Cantor minimal systems}, Internat. J. Math. \textbf{6} (1995), 559--579,
\href{https://doi.org/10.1142/S0129167X95000213}{doi:10.1142/S0129167X95000213}.

\bibitem{HKY11}
T. Hamachi, M. S. Keane and H. Yuasa, \emph{Universally measure-preserving homeomorphisms of Cantor minimal systems}, J. Anal. Math. \textbf{113} (2011), 1--51,
\href{https://doi.org/10.1007/s11854-011-0001-3}{doi:10.1007/s11854-011-0001-3}.

\bibitem{Kri80}
W. Krieger, \emph{On a dimension for a class of homeomorphism groups}, Math. Ann. \textbf{252} (1980), 87--95,
\href{https://doi.org/10.1007/BF01420115}{doi:10.1007/BF01420115}.

\bibitem{Mat02}
H. Matui, \emph{Topological orbit equivalence of locally compact Cantor minimal systems}, Ergodic Theory Dynam. Systems \textbf{22} (2002), 1871--1903,
\href{https://doi.org/10.1017/S0143385702000688}{doi:10.1017/S0143385702000688}.

\bibitem{Mat08}
H. Matui, \emph{An absorption theorem for minimal AF equivalence relations on Cantor sets}, J. Math. Soc. Japan \textbf{60} (2008), 1171--1185,
\href{https://doi.org/10.2969/jmsj/06041171}{doi:10.2969/jmsj/06041171}, \href{https://arxiv.org/abs/0712.0733}{arXiv:0712.0733}.

\bibitem{Mel26}
J. Melleray, \emph{A dynamical proof of Matui's absorption theorem}, Ann. H. Lebesgue \textbf{9} (2026), 815--837,
\href{https://doi.org/10.5802/ahl.276}{doi:10.5802/ahl.276}, \href{https://arxiv.org/abs/2501.17263}{arXiv:2501.17263}.

\bibitem{MR23}
J. Melleray and S. Robert, \emph{From invariant measures to orbit equivalence, via locally finite groups}, Ann. H. Lebesgue \textbf{6} (2023), 259--295,
\href{https://doi.org/10.5802/ahl.165}{doi:10.5802/ahl.165}, \href{https://arxiv.org/abs/2109.04701}{arXiv:2109.04701}. See also S. Robert's thesis, Lyon, 2023, \href{https://theses.fr/2023LYO10142}{theses.fr/2023LYO10142}.

\bibitem{OE26}
Claude Opus 5.6 (Anthropic), \emph{Free minimal actions of countable locally polycyclic groups on the Cantor set are orbit equivalent to \(\ZZ\)-actions}, preprint, 2026, \href{https://hexagonmath.org/2612.12737}{hexagon:2612.12737}.

\bibitem{Put89}
I. F. Putnam, \emph{The \(C^*\)-algebras associated with minimal homeomorphisms of the Cantor set}, Pacific J. Math. \textbf{136} (1989), 329--353,
\href{https://doi.org/10.2140/pjm.1989.136.329}{doi:10.2140/pjm.1989.136.329}.

\bibitem{Put98}
I. F. Putnam, \emph{On the \(K\)-theory of \(C^*\)-algebras of principal groupoids}, Rocky Mountain J. Math. \textbf{28} (1998), 1483--1518,
\href{https://doi.org/10.1216/rmjm/1181071727}{doi:10.1216/rmjm/1181071727}.

\bibitem{Put10}
I. F. Putnam, \emph{Orbit equivalence of Cantor minimal systems: a survey and a new proof}, Expo. Math. \textbf{28} (2010), 101--131,
\href{https://doi.org/10.1016/j.exmath.2009.06.002}{doi:10.1016/j.exmath.2009.06.002}.

\bibitem{Put17}
I. F. Putnam, \emph{Some classifiable groupoid \(C^*\)-algebras with prescribed \(K\)-theory}, Math. Ann. \textbf{370} (2018), 1361--1387,
\href{https://doi.org/10.1007/s00208-017-1598-z}{doi:10.1007/s00208-017-1598-z}, \href{https://arxiv.org/abs/1611.04649}{arXiv:1611.04649}.

\bibitem{Put18}
I. F. Putnam, \emph{Cantor minimal systems}, University Lecture Series \textbf{70}, American Mathematical Society, Providence, RI, 2018,
\href{https://doi.org/10.1090/ulect/070}{doi:10.1090/ulect/070}.

\bibitem{Put21}
I. F. Putnam, \emph{An excision theorem for the \(K\)-theory of \(C^*\)-algebras, with applications to groupoid \(C^*\)-algebras}, M\"unster J. Math. \textbf{14} (2021), 349--402,
\href{https://arxiv.org/abs/2008.09705}{arXiv:2008.09705}.
\end{thebibliography}
\end{document}